\documentclass[11pt]{amsart}

\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Optimal Private Release of Adaptive Linear Queries},
  pdfauthor={Yuhao Lei}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\OPT}{OPT}
\DeclareMathOperator{\err}{err}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Lap}{Lap}
\allowdisplaybreaks[1]
\title{Optimal Private Release of Adaptive Linear Queries}
\author{Yuhao Lei}
\address{Department of Mathematical Sciences, Carnegie Mellon University, Pittsburgh, PA~15213,~USA}
\email{yuhaolei@andrew.cmu.edu}
\date{}

\begin{document}

\begin{abstract}
For $N$ adaptive subset counts on $N$ bins, the minimax expected
maximum error under pure $\eps$-differential privacy is
$\Theta(\sqrt N/\eps)$ for $0<\eps\le1$. We determine the sharp rate
for bounded linear queries under pure and approximate privacy.
For any dimension and query budget, a fixed list of subset counts
attains the adaptive worst case up to constants. For general
adaptive queries of sensitivity one, we obtain optimal almost sure
bounds for $0<\delta\le1/2$.
\end{abstract}
\maketitle

\section{Introduction}

Start with an empty histogram on $N$ bins. Add independent Laplace
noises $Z_i$ of density $(\eps/2)e^{-\eps|z|}$ to the bins and
use this one noisy histogram to answer all subset counts. An analyst who
asks for the first $N-1$ bins separately can spend the last query
on the set of bins whose answers were positive. The expected error
on that query alone is
\[
 \E\sum_{i<N}(Z_i)_+
 =(N-1)\int_0^\infty \tfrac12 e^{-\eps u}\,du
 =\frac{N-1}{2\eps}.
\]
For $N$ subsets $S_t$ chosen in advance, write $X_t=\sum_{i\in S_t}Z_i$.
For $0<s\le\eps/2$,
\[
 e^{s\E\max_t|X_t|}
 \le \sum_{t=1}^N\E(e^{sX_t}+e^{-sX_t})
 \le 2N(1-s^2/\eps^2)^{-N}
 \le 2N e^{2Ns^2/\eps^2}.
\]
Taking $s=(\eps/2)\sqrt{\log(eN)/N}$ gives expected maximum error
$O(\sqrt{N\log(eN)}/\eps)$.

How much of the loss on the last query is unavoidable? Under pure
$\eps$-differential privacy, $0<\eps\le1$, one can answer all $N$
adaptive queries with expected maximum error $O(\sqrt N/\eps)$.
Some fixed list of subset counts already requires this order of
error. The linearity of the queries is essential. In the same square
case De~\cite[Theorem~2.2]{De12} proved a lower bound of order
$N/\eps$ for general queries of sensitivity one and small $\eps$.

\subsection{Main result}
The input is a histogram $x\in\N_0^N$ of unrestricted total mass.
In each of $T$ rounds the analyst chooses $q_t\in[-1,1]^N$ and
receives $o_t\in\R$ before choosing the next row. A subset count has $q_t\in\{0,1\}^N$. We measure error by
\[
 \err=\max_{t\le T}|o_t-\ip{q_t}x|.
\]
The mechanism knows $N,T,\eps,\delta$. The analyst may use the entire
public history and independent randomness. All rules are measurable.
For each fixed analyst, the law $P_x$ of the transcript, including
the queries, must satisfy
\begin{equation}\label{dp}
 P_x(E)\le e^\eps P_{x'}(E)+\delta
 \quad\text{for all measurable }E\text{ and }\norm{x-x'}_1=1
\end{equation}
as in~\cite{DMNS06}. We take $0\le\eps\le1$, $0\le\delta\le1/2$ and
\[
 \rho=\eps+\delta>0,\qquad W=1+\log(\rho/\delta),
\]
with $W=\infty$ for pure privacy. We write $\lesssim$ and $\asymp$ for bounds up to universal
constants and use natural logarithms.

For each mechanism we take the supremum over inputs and analysts
of either $\E\err$ or the quantile
\[
 \inf\{a\ge0:\Pr\{\err>a\}\le\beta\}.
\]
The minimax error is the infimum of this supremum over private
mechanisms. We allow the mechanism to depend on $\beta$.
We use $\inf\varnothing=\infty$ and $\log(1/0)=\infty$, so $\beta=0$
asks for an almost sure bound. In the offline problem the mechanism
can be optimized separately for each fixed list before we take the
worst list.

\begin{theorem}\label{main}
For $N,T\ge1$ let
\begin{equation}\label{rates}
 F=
 \begin{cases}
 \sqrt{T\min\{T,\log(eN/T),W\}},&T\le N,\\
 \sqrt{N\min\{N,\log(eT/N)\}},&T>N .
 \end{cases}
\end{equation}
The minimax expected maximum error is of order $F/\rho$.
For some absolute $\beta_0>0$ and all $0\le\beta\le\beta_0$,
the minimax error at failure probability $\beta$ is of order
\begin{equation}\label{quant}
 \frac{F+\min\{\log(1/\beta),W\}}{\rho}.
\end{equation}
The same bounds hold for the worst fixed list of subset counts,
even if the mechanism is given the list in advance. When $\beta=\delta=0$ no finite uniform bound is
possible.
\end{theorem}

Only the first line of \eqref{rates} involves $W$. Take $\eps=1$ and let $T$ grow.
For $N=\lceil T\log T\rceil$ the expected error is of order
$\sqrt{T\log\log T}$ both for $\delta=T^{-2}$ and for pure privacy.
For $N=2^T$ the two rates are $\sqrt{T\log T}$ and $T$, respectively.

\subsection{Bounded noise}
Consider now any database space with an adjacency relation. At each
round the analyst may select any real function $f_t$ satisfying
$|f_t(x)-f_t(x')|\le1$ for adjacent inputs.

\begin{theorem}\label{bounded}
For $\delta>0$ there is a random vector $Y\in\R^T$, drawn before the
first query, for which $o_t=f_t(x)+Y_t$ is $(\eps,\delta)$-private
against every adaptive analyst and
\begin{equation}\label{radius}
 \norm{Y}_\infty\lesssim\frac{\sqrt{TW}+W}{\rho}
 \qquad\text{almost surely}.
\end{equation}
Up to constants this is the smallest uniform almost sure bound, even
for a fixed list of subset counts on a sufficiently large universe.
\end{theorem}

Steinke and Ullman~\cite{SU20} asked how to avoid the loss from a union
bound over the queries. Ghazi, Kumar and Manurangsi~\cite{GKM21}
obtained expected maximum error $O(\sqrt{T\log(1/\delta)}/\eps)$ for
a given list. Dagan and Kur~\cite[Theorem~1]{DK22} obtained this bound
almost surely for adaptive queries using independent bounded noise when
$\log(1/\delta)\le T/(\log^2 T\,\log^4\log T)$, for large $T$.
Their lower bound also explains the difficulty of extending the
independent noise construction to smaller $\delta$.

Ghazi, Kumar and Manurangsi~\cite[Section~7]{GKM21} asked for an almost
sure bound throughout the range of $\delta$. At $\eps=1$,
Theorem~\ref{bounded} gives the proposed order whenever
$\log(1/\delta)\le T$. For smaller $\delta$ a single count already
requires error of order $\log(1/\delta)$, as we show in
Lemma~\ref{scalar}. For instance, at $\delta=\exp(-T/\log T)$ the noise in
\eqref{cut} has maximum norm $O(T/\sqrt{\log T})$ almost surely.

\subsection{Competing with the offline optimum}
For a deterministic matrix $A$ define
\[
 \OPT(A)=\inf_M\sup_x\E\norm{M(x)-Ax}_\infty
\]
over all private mechanisms given $A$ in advance. At the end of an interaction let $Q$ have rows $q_t^{\mathsf T}$.
We evaluate $\OPT$ at this realized matrix. For example, the analyst
may decide whether to ask a large query after seeing a noisy answer
to a small one. A large error and a large $\OPT(Q)$ can then occur
on exactly the same paths.

\begin{theorem}\label{comp}
Allow $q_t\in\R^N$. In each row below, $C$ denotes the infimum
of the constants for which a private mechanism can meet the given
guarantee on every input against every analyst.
\[
 \begin{array}{ll}
 \displaystyle\E\left[\frac{\err}{\OPT(Q)}\right]\le C
     & C\asymp F,\\[6pt]
 \displaystyle\Pr\{\err>C\OPT(Q)\}\le\beta
     & C\asymp F+\min\{\log(1/\beta),W\},\\[3pt]
 \displaystyle\E\err\le C\,\E\OPT(Q)
     & C\asymp\min\{T,F+W\}.
 \end{array}
\]
Here $0\le\beta\le\beta_0$. The orders are unchanged if
$\norm{q_t}_\infty\le1$ is imposed.
\end{theorem}

We use $0/0=0$ and $a/0=\infty$ for $a>0$. In the second row
$C=\infty$ when $\beta=\delta=0$. The last inequality is required
whenever $\E\OPT(Q)<\infty$. Each row allows a different mechanism.

For one bin under pure privacy, the expected ratio costs a constant
and the ratio of expectations costs order $T$ (Section~\ref{ratios}). Our lower bounds use rows of
widely different norms. The case in which every nonzero row has
maximum norm one remains open.

\subsection{Comparison with earlier bounds}
Bun, Steinke and Ullman~\cite{BSU17} studied the cost of answering
queries online. For linear queries, Nikolov, Tang and Ullman~\cite{NTU26}
gave an online factorization algorithm for oblivious lists. Nikolov
and Tang~\cite[Theorem~1.7]{NT26} obtained an adaptive guarantee under
approximate privacy in terms of $\gamma_2(Q)$, the minimum product
of the largest row norm of $U$ and largest column norm of $V$ over
factorizations $Q=UV$ with Euclidean norms. Their logarithmic
factors include a dependence on $\gamma_2(Q)/\norm{q_1}_\infty$
for a nonzero first row. On a structured matrix their bound can
be much smaller than the worst-case rate in \eqref{rates}.
For the offline factorization approach see~\cite{NTZ13,ENU20}.
For Theorem~\ref{comp} we adapt the scaled Hadamard example of~\cite[Section~5]{NTU26} to a stopping rule.

The sample size plays a different role in statistical query release.
For $n$ records and a fixed list of $T$ queries on $N$ points,
Fitzsimons~\cite{Fit26} and Zou~\cite{Zou26} obtained the conjectured
pure privacy bound of Nikolov and Ullman~\cite{NU21}, of order
$\sqrt{\log(2N)\log(2T)/(n\eps)}$ for averages at constant failure
probability. Zou's algorithm runs in polynomial time. Multiplying by
$n$ gives a count bound that grows with $n$. Our bounds hold uniformly in $n$. The rejection samplers in
Sections~\ref{noise} and~\ref{pure} need not be efficient.

The lower bounds draw on reconstruction~\cite{DN03,DY08}, the geometric
bounds of Hardt and Talwar~\cite{HT10} and De~\cite{De12}, and the
dependence on $\delta$ for one-way marginals~\cite{SU17}. For $T\ge N$
the dimension dependence at fixed privacy parameters already follows
from partial discrepancy~\cite{MN12,Vad17}. For the last comparison in Theorem~\ref{comp} we need to know
how many rows have large error. Lemma~\ref{hard} gives a lower
bound on that number.

\subsection{Where the logarithms enter}
Take $T=N$ and $\eps=1$. Suppose that at each round we add fresh
Gaussian noise of variance $\sigma^2$. At fixed answers $o$ and
fixed analyst randomness the rows are fixed as well. The log
likelihood satisfies
\[
 \partial_{x_i}^2\log p_x(o)
 =-\sigma^{-2}\sum_{t=1}^T q_{t,i}^2\ge -T/\sigma^2 .
\]
Now perturb each bin independently with probability $\pi$ by a
Laplace variable of rate one. Zou's input smoothing
estimate~\cite[Proposition~15]{Zou26} bounds the log likelihood
ratio on adjacent inputs by
$1+O(\sqrt{T\log(e/\pi)}/\sigma)$, for $\sigma\ge\sqrt T$.
Taking $\pi=1/N$ keeps the expected $\ell_1$ perturbation at one.
The estimate then calls for $\sigma$ of order $\sqrt{T\log(eN)}$,
and the maximum absolute Gaussian noise costs a further factor
of order $\sqrt{\log(eT)}$.

We can afford a much larger $\pi$ if we subtract the effect of
the perturbation as the queries arrive. This subtraction must itself
be private. For example, if we answer on $x+w_1$ and correct on
$-w_1+w_2$, the two targets add to $\ip{q_t}{x+w_2}$.
Only $w_2$ remains in the error, but $w_1$ occurs in both
likelihoods. This is the reason for the weight $G$ in
Lemma~\ref{smooth}.

The corrections follow the iterative database construction
of~\cite{HR10,GRU12,NT26}. The mechanism can test its current
approximation often and change it rarely. By sharing one random threshold across tests, we bound the
curvature in terms of the number of changes. For the answers themselves
we need a noise law whose maximum coordinate has bounded expectation
at unit scale, yet whose log density has the same lower curvature
bound as the Gaussian above. We construct it in Section~\ref{noise}.

\section{Fixed queries that force a large error}

Chaining \eqref{dp} along a path of $g$ unit steps gives privacy
parameters $g\eps$ and
\begin{equation}\label{group}
 \delta_g=\delta\sum_{i=0}^{g-1}e^{i\eps}
 \le g\delta e^{g\eps}\le g\rho e^{1-W+g\rho}.
\end{equation}
For $g_0=\max\{1,\lfloor1/(16\rho)\rfloor\}$ we have
$g_0\asymp1/\rho$, $g_0\eps\le1$ and $\delta_{g_0}\le1/2$.
Indeed, if $g_0>1$ then $\delta_{g_0}\le e^{1/16}/16$.
For a test of two inputs at distance $g_0$ with error probabilities
$\alpha_0,\alpha_1$, privacy in the two directions gives
\[
 2-\alpha_0-\alpha_1\le e^{g_0\eps}(\alpha_0+\alpha_1)+2\delta_{g_0},
 \qquad
 \frac{\alpha_0+\alpha_1}{2}\ge
 \frac{1-\delta_{g_0}}{1+e^{g_0\eps}}\ge\frac1{2(1+e)}.
\]

\begin{lemma}\label{scalar}
If $a$ is the largest absolute entry of $A$, then
$\OPT(A)\gtrsim a/\rho$. For every private answer to the query
$x_1$, the supremum over inputs of its error quantile at failure
probability $0\le\beta\le\beta_0$ is at least
$c\min\{\log(1/\beta),W\}/\rho$.
\end{lemma}
\begin{proof}
Use a row attaining $a$ in column $i$ to test $0$ against $g_0e_i$,
choosing the closer true answer. A wrong decision costs at least
$ag_0/2$ in absolute error. This gives the expectation bound and,
for $a=1$, a constant-probability lower bound of order $1/\rho$.

Let $v=\min\{\log(1/\beta),W\}$. For $48\le v<\infty$, take
$g=\lfloor v/(16\rho)\rfloor\ge v/(32\rho)$. If the answer were
within $g/3$ with probability at least $1-\beta$ at both $0$ and
$ge_1$, applying \eqref{group} to $[-g/3,g/3]$ would give
\[
 1-\beta\le e^{g\eps}\beta+\delta_g
 \le (1+ev/16)e^{-15v/16}<1-\beta .
\]
For $v=\infty$ this argument works with every finite $v\ge48$.
For $v<48$ use the test above with $\beta_0<1/(2(1+e))$.
\end{proof}

Write
\begin{equation}\label{dims}
 d=\min(N,T),\qquad B=\min\{d,\log(eN/d)\},\qquad
 L=\min\{d,\log(eT/d)\}.
\end{equation}
At least one of $B,L$ equals one, and $F^2=dL\min\{B,W\}$.
The two logarithms play different roles in the construction below.
We use extra bins to encode more bits per symbol. With many more
queries than bins, we can instead afford to look for rows on which
a random sum is unusually large.

\begin{lemma}\label{hard}
There are an absolute constant $c>0$, an odd $r\ge1$, and an
$m\times N$ zero-one matrix $A$ with $mr\le T$ such that for every
private release $Y$ of $Ax$ there is an input $x$ with
\begin{equation}\label{many}
 \Pr_x\big\{\#\{i:|Y_i-(Ax)_i|\ge cF/\rho\}\ge m4^{-r}\big\}\ge c .
\end{equation}
\end{lemma}

\begin{proof}
Put $\eta=1/(4(1+e))$, $b=2^{-13}$ and $a=\eta b/256$.
If $d<8/(\eta b)$, then $F\le d$ is bounded by an absolute
constant, so we may take $m=r=1$ and use the two-point test.
Otherwise set
\[
 \ell=1+32\lfloor a\min(B,W)\rfloor,\quad
 n=\lfloor bd/\ell\rfloor,\quad
 s=1+\lfloor aL\rfloor,\quad r=2s+1,\quad m=\lfloor T/r\rfloor .
\]
We reserve $2^\ell-1$ bins for each of $n$ independent uniform
$\ell$-bit symbols. The zero symbol leaves its bins empty. Each
other symbol puts $g=\max\{1,\lfloor\ell/(16\rho)\rfloor\}$ records
in its own bin. Call this family of histograms $\mathcal X$.
The bins fit, since
\[
 n2^\ell\le2bd\,e^{32aB\log2}\le 2ebN\le N .
\]
Also $B=1$ or $L=1$, so
\[
 \ell s\le1+32ad\le\eta bd/4,\qquad
 n\ge bd/(2\ell),\qquad s\le\eta n/2 .
\]

Fix the other symbols and denote by $x_z$ the histogram when the
remaining symbol is $z$. For $\ell=1$ every decoder errs on this
symbol with probability at least $2\eta$. For $\ell>1$ we have
$33\le\ell\le1+32aW\le W$ and $g\rho\le\ell/16$. Comparing each $x_z$ with
$x_0$ gives
\begin{align*}
 2^{-\ell}\sum_z\Pr_{x_z}\{\widehat z=z\}
 &\le e^{g\eps}2^{-\ell}\sum_z\Pr_{x_0}\{\widehat z=z\}+\delta_g\\
 &\le e^{\ell/16}2^{-\ell}+(\ell/16)e^{1-15\ell/16}<1/2 .
\end{align*}
Thus the number $D$ of incorrectly decoded symbols satisfies
\[
 2\eta n\le\E D\le \eta n+n\Pr\{D\ge\eta n\},
 \qquad \Pr\{D\ge\eta n\}\ge\eta .
\]

Choose the entries of $A$ independently and uniformly from $\{0,1\}$.
For two histograms differing in at least $\eta n$ symbols, put
$w=(x-x')/g$. Its nonzero entries are signs. Split their support
into $s$ groups as equally as possible, each of size at least
$\eta n/(2s)$. For a row $q=(\one+\xi)/2$ with independent random
signs $\xi_i$,
\[
 2\ip qw=\sum_iw_i+\sum_i\xi_iw_i .
\]
Choose the sign $\zeta$ of the first sum, taking $\zeta=1$ at zero.
The random sum $S_h$ on a group of size $h$ satisfies
$\E S_h^2=h$ and $\E S_h^4=h+6\binom h2=3h^2-2h$.
By symmetry and Paley--Zygmund applied to $S_h^2$,
\[
 \Pr\{\zeta S_h\ge\sqrt h/2\}\ge
 \frac{(1-1/4)^2 h^2}{2(3h^2-2h)}\ge\frac3{32}.
\]
With probability at least $16^{-s}$ all groups succeed. On this event
\[
 |\ip q{x-x'}|\ge\frac{gs}4\sqrt{\frac{\eta n}{2s}}
 \asymp\frac{\ell}{\rho}\sqrt{\frac d\ell L}
 \asymp F/\rho .
\]
Here $\ell\asymp\min(B,W)$, $s\asymp L$ and $g\asymp\ell/\rho$.

Take $R=c_1F/\rho$ so that the last display gives separation at
least $2R$. We need one matrix that works for all these pairs.
Since $a\le1/64$, $r\le 3+L/32\le T$ and
\[
 r16^s\le64L e^{L/16}\le128e^{L-1}\le128T/d,
 \qquad m16^{-s}\ge \frac{T}{2r16^s}\ge d/256 .
\]
Here we used $Le^{-15L/16}\le16/(15e)$.
For each pair the number of separating rows dominates a
$\operatorname{Bin}(m,16^{-s})$ variable. By the Chernoff bound,
the probability that any such pair has fewer than $m16^{-s}/2$ separating rows is at most
\[
 |\mathcal X|^2 e^{-m16^{-s}/8}
 \le\exp\{(2b\log2-1/2048)d\}<1 .
\]

Fix such a matrix. Decode $Y$ by choosing a minimizer $\widehat x$
of $M(u)=\#\{i:|Y_i-(Au)_i|\ge R\}$ over $\mathcal X$, with a
fixed ordering for ties. On $D\ge\eta n$ each separating row
contributes to at least one of the two counts, whence
\[
 m16^{-s}/2\le M(x)+M(\widehat x)\le2M(x).
\]
Since $16^{-s}/4=4^{-r}$, averaging over the uniform input gives
\eqref{many} for some $x$, with $c=\min(c_1,\eta)$ decreased if
necessary for bounded $d$.
\end{proof}

Pad $A$ with zero rows. The expected maximum error is at least
$c^2F/\rho$, and its quantile is at least $cF/\rho$ for $\beta_0<c$.
The matrix has a nonzero entry by \eqref{many}. Restricting the
input to that column gives a single count in the corresponding
row. Thus Lemma~\ref{scalar} supplies the other term of
\eqref{quant} for the very same list, since
$\max(u,v)\ge(u+v)/2$.
This proves the lower bounds of Theorem~\ref{main}. For
Theorem~\ref{bounded} take $N\ge Te^T$ and $\beta=0$. Then
$\sqrt{T\min(T,W)}+W\asymp\sqrt{TW}+W$, since $\sqrt{TW}\le W$
when $W\ge T$.

\section{Correlated noise and bounded error}\label{noise}

\subsection{A density for answers and comparisons}
A vector of $p$ noises will serve either $p$ direct answers or
up to $p$ comparisons with at most $k$ positive outcomes. In the
first case $k=p$. In the second we want the curvature to depend
on $k$, even when $p$ is much larger.

Let $H(t)=(1+e^{-t})^{-1}$ and write $\ell=H'$ for the logistic
density. Given $1\le k\le p$, set $\lambda_j=2^{j-1}$, $a_j=k8^{-j}$
and stop at the first $m$ with $\lambda_m\ge\log(ek)$. Put
\begin{equation}\label{density}
 Z_j(z)=\sum_{i=1}^p\cosh(\lambda_j z_i),\qquad
 V(z)=\sum_{j=0}^m a_j\log\frac{Z_j(z)}p .
\end{equation}
Draw $z$ with density $\mathcal Z^{-1}e^{-V(z)}\prod_i\ell(z_i)$
on $\R^p$, where $\mathcal Z$ is the integral of the numerator.
Since $V\ge0$, rejection from the product law is possible.

\begin{lemma}\label{noiselemma}
For all $z,h\in\R^p$,
\begin{equation}\label{curved}
 \norm{\nabla V(z)}_1\le 2k/3,\qquad
 0\le D^2V(z)[h,h]\le(k/2)\norm h_\infty^2 .
\end{equation}
For $u\ge C\log(ep/k)$,
\begin{equation}\label{maxtail}
 \Pr\{\norm z_\infty>u\}\le
 \exp\big(-cku/\log^2(ek)\big).
\end{equation}
In particular $\E\norm z_\infty\lesssim\log(ep/k)$.
\end{lemma}
\begin{proof}
Choose $(i,\zeta)\in\{1,\ldots,p\}\times\{-1,1\}$ with probability
$e^{\zeta\lambda_j z_i}/(2Z_j)$. Differentiating the sum of
exponentials along $h$ gives
\[
 D\log Z_j[h]=\E(\zeta\lambda_j h_i),\qquad
 D^2\log Z_j[h,h]=\Var(\zeta\lambda_j h_i)
 \le\lambda_j^2\norm h_\infty^2 .
\]
The first identity gives $\norm{\nabla\log Z_j}_1\le\lambda_j$
by duality. This proves \eqref{curved}, since
\[
 \sum_{j\ge0}a_j\lambda_j=\tfrac k2\sum_{j\ge0}4^{-j}=2k/3,
 \qquad \sum_{j\ge0}a_j\lambda_j^2=\tfrac k4\sum_{j\ge0}2^{-j}=k/2 .
\]

The role of the last scale is easiest to see by temporarily
removing it. Denote the resulting potential by $V_-$. Write $\E_-$ for expectation under the
corresponding normalized density. For $j<m$ take
$b_i=\sinh(\lambda_j z_i)/Z_j$. Differentiation and the double-angle
identity give
\[
 \operatorname{div}b=\lambda_j(1-\norm b_2^2),\qquad
 \norm b_2^2=\frac{Z_{j+1}-p}{2Z_j^2}.
\]
All scales contribute with the same coordinatewise signs to
$\nabla V_-$. Also $b_i(\log\ell)'(z_i)=b_i(1-2H(z_i))\le0$.
Integrating by parts, with no boundary term since $|b_i|\le1$ and
$\ell$ decays exponentially, gives
\begin{align*}
 a_j\lambda_j\E_-\norm b_2^2
 &\le\E_-\ip b{\nabla V_-}
 =\E_-\left[\operatorname{div} b+\sum_i b_i(\log\ell)'(z_i)\right]
 \le\lambda_j,\\
 \E_-\frac{Z_{j+1}}{Z_j^2}
 &=2\E_-\norm b_2^2+p\,\E_- Z_j^{-2}
 \le 2/a_j+1/p\le3\cdot8^j/k .
\end{align*}

For fixed other coordinates the weight $w=e^{-V_-}$ decreases in
$|z_i|$, whereas $f=\cosh(z_i/2)$ increases. For independent
logistic $U,U'$ this gives
$2\operatorname{Cov}(f(U),w(U))=\E[(f(U)-f(U'))(w(U)-w(U'))]\le0$.
Consequently
\[
 \E_- Z_0\le p\int_\R\cosh(t/2)\ell(t)\,dt
 =\frac p2\int_0^1\frac{du}{\sqrt{u(1-u)}}=\frac{\pi p}2 ,
 \qquad u=H(t).
\]
Set $u_j=\E_-\log(Z_j/k)$, finite since $\log(Z_j/p)\le
\lambda_j\norm z_\infty$. Jensen's inequality yields
\begin{align*}
 u_{j+1}-2u_j
 &=\E_-\log(kZ_{j+1}/Z_j^2)\le\log(3\cdot8^j),\\
 2^{-m}u_m
 &\le\log(\pi p/(2k))+\sum_{j\ge0}2^{-j-1}\log(3\cdot8^j)
 =\log(12\pi p/k).
\end{align*}
Thus $\E_-\log(Z_m/p)\le u_m\lesssim\lambda_m\log(ep/k)$.

When we restore the last term, Jensen's inequality gives
\[
 \E_-(Z_m/p)^{-a_m}\ge e^{-a_m\E_-\log(Z_m/p)}
 \ge e^{-Ca_m\lambda_m\log(ep/k)} .
\]
On $\{\norm z_\infty>u\}$ we have $Z_m\ge e^{\lambda_m u}/2$, whence
\[
 \Pr\{\norm z_\infty>u\}
 \le\exp\{-a_m[\lambda_m u-\log(2p)-C\lambda_m\log(ep/k)]\}.
\]
Now $\log(2p)\le 2\lambda_m\log(ep/k)$ and
$a_m\lambda_m=k/(8\lambda_m^2)$, with
$\log(ek)\le\lambda_m<2\log(ek)$. This proves \eqref{maxtail}.
Integration adds at most $\log^2(ek)/(ck)=O(1)$ to the threshold
$C\log(ep/k)$.
\end{proof}

\subsection{Shifting an adaptive transcript}
Take $p=k=T$. Let $g$ denote the density of $\sigma z$ and set
$a(y)=\norm y_\infty$. By Lemma~\ref{noiselemma} and $(\log\ell)''=-2\ell\ge-1/2$,
\begin{equation}\label{direct}
 \E_g a\le C_*\sigma,\qquad
 D^2\log g(y)[h,h]\ge
 -\frac{T\norm h_\infty^2+\norm h_2^2}{2\sigma^2}
 \ge-r^2\norm h_\infty^2,\qquad r=\sqrt T/\sigma .
\end{equation}
Draw $Y$ with density $g$ and answer $o_t=f_t(x)+Y_t$.
Fix the analyst's coins. For a vector $o$ of answers, evaluate
$f_t$ at the history $o_{<t}$ and put
\[
 y_t=o_t-f_t(x),\qquad h_t=f_t(x)-f_t(x'),\qquad
 \Phi_s(o)=y+sh ,
\]
where $x'$ is adjacent to $x$. In particular $\norm h_\infty\le1$.
Although $h$ depends on the answers, each coordinate has the form
$(\Phi_s)_t=o_t+c_t(o_{<t})$. Integrating first
in $o_T$, then in $o_{T-1}$ and so on, gives
\[
 \int_{\R^T} b(\Phi_s(o))\,do=\int_{\R^T} b(u)\,du
\]
for every nonnegative measurable $b$. In particular, the answer
densities at $x,x'$ are $g(y),g(y+h)$.

Write $S=D\log g(y)[h]$. At fixed $o$, Taylor's inequality gives
$g(y+sh)\ge g(y)e^{sS-s^2r^2/2}$. Thus, with expectation over
answers at $x$,
\[
 1=\int g(\Phi_s(o))\,do\ge e^{-s^2r^2/2}\E_x e^{sS},
 \qquad \Lambda=\log\frac{g(y)}{g(y+h)}\le -S+r^2/2 .
\]
In particular, for every $\alpha>1$,
\[
 D_\alpha(P_x\Vert P_{x'})
 =\frac{\log\E_x e^{(\alpha-1)\Lambda}}{\alpha-1}
 \le\frac{(\alpha-1)+(\alpha-1)^2}{\alpha-1}\frac{r^2}2
 =\alpha r^2/2 .
\]
This is $r^2/2$-zCDP in the sense of Bun and Steinke~\cite{BS16}.
Taking $\sigma=\sqrt{T/(2\eta)}$ gives expected maximum error
$O(\sqrt{T/\eta})$ under $\eta$-zCDP. For a randomized analyst, average the exponential moment bound
over the coins and then discard the coins by postprocessing.

\begin{proof}[Proof of Theorem~\ref{bounded}, upper bound]
Take
\[
 \kappa=\rho/64,\qquad \sigma=\sqrt{TW}/\kappa,\qquad
 R=C_*\sigma+(W+5)/\kappa .
\]
The noise has density proportional to
\begin{equation}\label{cut}
 g(y)\big(e^{-\kappa a(y)}-e^{-\kappa R}\big)_+ .
\end{equation}
Its support gives \eqref{radius}. For privacy, introduce
$\widetilde g=g e^{-\kappa a}/Z_*$, where by \eqref{direct}
$Z_*=\E_g e^{-\kappa a}\ge e^{-C_*\kappa\sigma}$.
Let $p,p'$ be the answer densities for this intermediate law,
and $\widetilde\Lambda=\log(p/p')$. Since
$|a(y+sh)-a(y)|\le |s|$, the shift calculation gives
\[
 1\ge\E_p\exp(sS-s^2r^2/2-\kappa |s|),\qquad
 \widetilde\Lambda\le -S+\kappa+r^2/2 .
\]
Put $d_0=2\kappa+r^2/2\le3\kappa$, since $r=\kappa/\sqrt W$.
For $u\ge0$ the Chernoff bound with
$s=-(\eps+u-d_0)_+/r^2$ yields
\[
 \Pr_p\{\widetilde\Lambda>\eps+u\}
 \le\exp\{-(\eps+u-d_0)_+^2/(2r^2)\}.
\]
It follows that
\begin{align*}
 \int(p-e^\eps p')_+
 &=\E_p(1-e^{\eps-\widetilde\Lambda})_+
 \le\E_p(\widetilde\Lambda-\eps)_+\\
 &\le\int_0^\infty e^{-(\eps+u-d_0)_+^2/(2r^2)}\,du\\
 &\le
 \begin{cases}
 d_0+\sqrt{\pi/2}\,r\le5\kappa,&\delta\ge\eps,\\
 \sqrt{\pi/2}\,r e^{-\eps^2/(8r^2)}
 \le(\rho/32)e^{-128W},&\delta<\eps .
 \end{cases}
\end{align*}
In the second case $d_0\le\eps/2$ and
$(\eps+u-d_0)^2\ge\eps^2/4+u^2$. Both bounds are at most
$\delta/4$ since $\delta=\rho e^{1-W}$ and in the first case
$\rho\le2\delta$.

It remains to multiply by $\chi(a)=(1-e^{\kappa(a-R)})_+$.
Write $a'=a(y+h)$. The inequality $|a-a'|\le1$ gives
\begin{align*}
 1-\E_p\chi(a)&\le\E_p e^{\kappa(a-R)}
 =e^{-\kappa R}/Z_*\le e^{-W-5},\\
 \E_p|\chi(a)-\chi(a')|
 &\le (e^\kappa-1)e^{-\kappa R}/Z_*
 \le 2\kappa e^{-W-5}=\delta e^{-6}/32 .
\end{align*}
The two normalizers agree by the change of variables for
$\Phi_0,\Phi_1$. Decomposing the difference gives
\[
 p\chi(a)-e^\eps p'\chi(a')
 =\chi(a')(p-e^\eps p')+p(\chi(a)-\chi(a')) .
\]
Since $0\le\chi\le1$,
\[
 \frac{\int(p\chi(a)-e^\eps p'\chi(a'))_+}{\E_p\chi(a)}
 \le \frac{\int(p-e^\eps p')_+ +\E_p|\chi(a)-\chi(a')|}
 {1-e^{-W-5}}\le\delta .
\]
This holds for each ordered pair of adjacent inputs.
\end{proof}

\section{Smoothing and online correction}\label{tools}

In the rest of the upper bound we work with real inputs $v\in\R^N$
and linear queries in the unit cube. Fixing a transcript fixes every
query on that path. All derivatives below are taken with this
transcript held fixed. We say a positive likelihood $f$ has curvature
bound $r$ if on each coordinate line
\begin{equation}\label{taylor}
 \log f(t+w)\ge\log f(t)+w(\log f)'(t)-r^2w^2/2 .
\end{equation}
It suffices that $(\log f)''\ge-r^2$. The formulation \eqref{taylor}
will also cover the squared distance to a ball at its boundary.

\subsection{Integrating out a shared perturbation}
Write $\Lap(\kappa)$ for the law with density
$(\kappa/2)e^{-\kappa|w|}$ and put
$\nu_{\pi,\kappa}=(1-\pi)\delta_0+\pi\Lap(\kappa)$.
The case $G=1$, $\psi=0$ of the next lemma is the smoothing estimate
of Zou~\cite[Lemma~14 and Proposition~15]{Zou26}. The weight $G$ accounts for the remaining layers.

\begin{lemma}\label{smooth}
Suppose $f,G$ are bounded positive functions on $\R$, $f$ satisfies
\eqref{taylor}, $\Lip(\log G)\le \gamma$ and $\psi\ge0$ is $b_0$-Lipschitz.
For $0<r\le\kappa$ and $0<\pi\le1$ the function
\[
 A(t)=\int f(t+w)e^{-\psi(t+w)}G(-w)\,d\nu_{\pi,\kappa}(w)
\]
satisfies
$\Lip(\log A)\le \gamma+\kappa+2b_0+Cr\sqrt{\log(e/\pi)}$.
\end{lemma}
\begin{proof}
Split the atom from the continuous part, $A=(1-\pi)a+\pi g$,
where $a(t)=f(t)e^{-\psi(t)}G(0)$. With $u=t+w$ we get
\[
 g(t)=\frac\kappa2\int_\R
 f(u)e^{-\psi(u)}G(t-u)e^{-\kappa|t-u|}\,du .
\]
Changing $t$ by $h$ multiplies the integrand by at most
$e^{b|h|}$, $b=\gamma+\kappa$. Hence $\Lip(\log g)\le b$.

The atom can have a much larger logarithmic derivative. Put
$s=|(\log f)'(t)|$. If $s>b+b_0$, integrate over the half-line
where $w(\log f)'(t)\ge0$ and use \eqref{taylor}. With
$v=(s-b-b_0)/r$,
\begin{align*}
 \frac{g(t)}{a(t)}
 &\ge\frac\kappa2\int_0^\infty
 e^{(s-b-b_0)z-r^2 z^2/2}\,dz\\
 &=\frac{\kappa}{2r}e^{v^2/2}\int_{-v}^\infty e^{-u^2/2}\,du
 \ge c e^{v^2/2}.
\end{align*}
Thus the weight $\omega=(1-\pi)a/A$ is at most
$(1+c\pi e^{v^2/2})^{-1}$. Almost everywhere,
\[
 |(\log A)'|
 \le\omega(s+b_0)+(1-\omega)b
 \le b+2b_0+\frac{rv}{1+c\pi e^{v^2/2}} .
\]
For $v\le2\sqrt{\log(e/\pi)}$ drop the denominator. Above that
threshold $\pi e^{v^2/2}\ge e^{v^2/4}$ and $ve^{-v^2/4}$ is bounded.
If $s\le b+b_0$, the convex combination is at most $b+2b_0$.
By \eqref{taylor}, $\log f(t)+r^2t^2/2$ has a supporting line
at every point and is convex. Hence $\log f$ and $\log A$ are
locally Lipschitz and the derivative bound integrates.
\end{proof}

Suppose $w_1,\ldots,w_J$ are independent, with $w_i$ having independent
coordinates of law $\nu_{\pi_i,\kappa_i}$. The inputs to the $J$ layers
are
\begin{equation}\label{chain}
 v_0=v+w_1,\qquad v_j=-w_j+w_{j+1}\quad(1\le j<J).
\end{equation}
For $1\le j<J$ the perturbation $w_j$ appears with opposite signs
in two consecutive layers. The last one appears only once, so
$\sum_{j<J}v_j=v+w_J$. For a product of factors
$f_j(v_j)e^{-\psi_j(v_j)}$, set $G_J=1$ and integrate backwards,
\begin{equation}\label{rec}
 G_j(z)=\E_{w_{j+1}}\!\left[
 f_j(z+w_{j+1})e^{-\psi_j(z+w_{j+1})}G_{j+1}(-w_{j+1})\right].
\end{equation}
By Fubini, $G_0(v)=\E\prod_{j<J} f_j(v_j)e^{-\psi_j(v_j)}$.
Here and in \eqref{rec} the expectation uses the independent laws
before any change of measure.

Suppose $f_j$ is positive and bounded with curvature bound
$r_j\le\kappa_{j+1}$ and $\psi_j\ge0$ has Lipschitz constant $b_j$
in each coordinate. Write $\Lip_1$ for the Lipschitz constant in
$\ell_1$. Fixing all but one coordinate of $w_{j+1}$ gives the
integral in Lemma~\ref{smooth} with $\gamma=\Lip_1(\log G_{j+1})$.
The same likelihood ratio bound holds on integrating out the other
coordinates. Changing the input coordinates one at a time and
iterating from $\Lip_1(\log G_J)=0$ yields
\begin{equation}\label{cost}
 \Lip_1(\log G_0)\le \sum_{j<J}\left(\kappa_{j+1}+2b_j+
              Cr_j\sqrt{\log(e/\pi_{j+1})}\right).
\end{equation}

\subsection{A threshold shared by many comparisons}
Fix $1\le k\le T$ and $p=4T$. Draw $b\sim\Lap(k)$ independently
of $z$ from \eqref{density}. Consider a sequence
of at most $p$ tests
\begin{equation}\label{test}
 d_i(v)\ge b+z_i ,
\end{equation}
with at most $k$ positive outcomes. On each given history $d_i$ is
affine with coefficients bounded in absolute value by $1/\sigma$.
Only the bits are recorded. We allow stopping on the basis of the
bits already observed.

\begin{lemma}\label{bits}
Each feasible bit transcript has curvature bound $C\sqrt k/\sigma$.
\end{lemma}
\begin{proof}
Fix the bits. Given $b$, let $a_i=d_i(v)-b$ and write $\eta_i=1$ for
a positive test and $-1$ otherwise. Under the product logistic law the
probability of that bit is $H(\eta_i a_i)$. With independent uniform
$u_i\in(0,1)$, a sample from the conditional law on its half-line
is given by
\begin{align*}
 z_i&=\eta_i H^{-1}(u_i H(\eta_i a_i))\\
 &=a_i+\eta_i\log u_i-\eta_i\log(1+(1-u_i)e^{\eta_i a_i}),\\
 \frac{\partial z_i}{\partial a_i}
 &=\frac1{1+(1-u_i)e^{\eta_i a_i}},\qquad
 \left|\frac{\partial^2 z_i}{\partial a_i^2}\right|
 =\frac{(1-u_i)e^{\eta_i a_i}}{(1+(1-u_i)e^{\eta_i a_i})^2}
 \le\tfrac14 .
\end{align*}
Use $z_i=H^{-1}(u_i)$ for unused coordinates. If $I$ is the set of
tested indices, the probability of the prescribed bits is
\[
 f(v)=\mathcal Z^{-1}\int_{\R\times(0,1)^p} J(v,b,u)\,db\,du,\qquad
 J(v,b,u)=\tfrac k2 e^{-k|b|-V(z(a,u))}\prod_{i\in I} H(\eta_i a_i).
\]
The unused coordinates are integrated here because $V$ couples them
to the tested ones.

For an input coordinate derivative $D$,
$\norm{Dz}_\infty\le1/\sigma$ and
$\norm{D^2z}_\infty\le1/(4\sigma^2)$. By \eqref{curved},
\begin{align*}
 |D^2(V\circ z)|
 &\le D^2V(z)[Dz,Dz]+|\ip{\nabla V(z)}{D^2z}|
 \le \frac{k}{2\sigma^2}+\frac{2k}{12\sigma^2}
 =\frac{2k}{3\sigma^2},\\
 |\partial_b(V\circ z)|&\le\norm{\nabla V}_1\norm{\partial_b z}_\infty
 \le 2k/3 .
\end{align*}
Since $a_i$ is affine and $(\log H)''(a)=-H(a)H(-a)$,
\[
 D^2\log J\ge-\sigma^{-2}\left(2k/3+\sum_{i\in I} H(a_i)\right).
\]
A pointwise estimate of the sum would cost $p$. Its average can
be read off from the derivative in the shared threshold.
Indeed $\partial_b\log H(\eta_i a_i)=H(a_i)-\one_{\{\eta_i=1\}}$.
If $m_+$ tests are positive and $\E_J$ denotes expectation with
density $J/\int J$, we have
\begin{align*}
 0=\frac{\int\partial_b J}{\int J}
 &=-k\E_J\operatorname{sgn}(b)+\E_J\sum_{i\in I}H(a_i)
     -m_+-\E_J\partial_b(V\circ z),\\
 \E_J\sum_{i\in I} H(a_i)&\le k+m_++2k/3\le 8k/3 .
\end{align*}
The first integral vanishes since $J$ is continuous at zero and
vanishes at both ends of the $b$-axis. Consequently
\[
 D^2\log f
 =\frac{\int D^2 J}{\int J}
 -\left(\frac{\int DJ}{\int J}\right)^2
 =\E_J D^2\log J+\Var_J(D\log J)\ge-\frac{10k}{3\sigma^2}.
\]
For fixed $p,k,\sigma$ the first two log derivatives in $v$ are
bounded, and $J\le(k/2)e^{-k|b|}$. These bounds justify both
differentiations under the integral.
\end{proof}

\subsection{Correcting a residual}
Fix $\theta,\sigma>0$ and maintain $h\in\R^N$, initially zero. For the current row $q$, try
$s=1$ and then $s=-1$ in \eqref{test}, using a fresh coordinate for
each test and taking
\[
 d_i(v)=\frac{s\ip q{v-h}-\theta}{\sigma}.
\]
On a positive test set $h\leftarrow h+(\theta/N)sq$ and start again
with the positive sign on the same row. After two negative tests,
return $\ip qh$ and move to the next row. At the $k$th update freeze
$h$ and answer the current and all subsequent rows from it. Each pass through the signs uses at most two tests and either
finishes a row or makes an update. Hence there are at most
$2(T+k)\le 4T$ tests. Once the preceding rows and bits are fixed, $h$ is known.
The coefficient of $v_l$ in $d_i$ is $s q_l/\sigma$,
of magnitude at most $1/\sigma$, as required by Lemma~\ref{bits}.

Suppose
\begin{equation}\label{noexit}
 N\norm v_2^2\le k\theta^2/4,\qquad
 \sigma(|b|+\norm z_\infty)\le\theta/4 .
\end{equation}
Two negative tests imply, for each sign $s$,
$s\ip q{v-h}<\theta+\sigma(b+z_i)\le5\theta/4$.
A positive test implies $s\ip q{v-h}\ge
\theta+\sigma(b+z_i)\ge3\theta/4$.
Since $\norm q_2^2\le N$, the update satisfies
\begin{align*}
 N\norm{v-h_{\rm new}}_2^2-N\norm{v-h}_2^2
 &=-2\theta s\ip q{v-h}+(\theta^2/N)\norm q_2^2\\
 &\le-3\theta^2/2+\theta^2=-\theta^2/2 .
\end{align*}
After $k$ updates the energy would be at most
$k\theta^2/4-k\theta^2/2<0$. Thus \eqref{noexit} ensures that
every answer has error at most $5\theta/4$. Without either
assumption we still have
\[
 |\ip q{v-h}|\le \sqrt N\norm v_2+\norm h_1
 \le\sqrt N\norm v_2+k\theta,
\]
because each update has $\ell_1$ norm at most $\theta$.

\section{The pure privacy upper bound}\label{pure}

With $d,B,L$ as in \eqref{dims}, write $F_0=\sqrt{dBL}$ for the
value of $F$ under pure privacy.

\begin{proposition}\label{pureprop}
For each $s\ge1$ there is an online mechanism on real inputs $x$
whose transcript laws satisfy
\begin{equation}\label{metric}
 P_x(E)\le e^{C\norm{x-x'}_1}P_{x'}(E)
\end{equation}
and whose error for adaptive rows in the unit cube satisfies
\[
 \Pr\{\err>C(F_0+s)\}\le e^{-s}.
\]
For $s=1$ the same mechanism gives $\E\err\lesssim F_0$.
\end{proposition}

\begin{proof}
If $BL=d$, then $F_0=d$. For $N\le T$ add independent $\Lap(1)$
noise to the bins and use the resulting histogram throughout. For
$T<N$ add a vector of density proportional to $e^{-\norm z_\infty}$
to the $T$ answers. In the first case the change in the log density
is bounded by $\norm{x-x'}_1$ by the triangle inequality. In the
second, use the triangular translation of Section~\ref{noise} at
fixed answers, for which
$\max_t|\ip{q_t}{x-x'}|\le\norm{x-x'}_1$.

In either case the error is at most the noise radius $U$ in the
relevant norm ($\ell_1$ or $\ell_\infty$). A ball of radius $u$
has volume proportional to $u^d$, so
\[
 \E e^{aU}=
 \frac{\int_0^\infty u^{d-1}e^{-(1-a)u}\,du}
      {\int_0^\infty u^{d-1}e^{-u}\,du}
 =(1-a)^{-d}\quad(a<1).
\]
Thus $\E U=d$ and $\Pr\{U>2(d\log 2+s)\}\le e^{-s}$.

For the rest of the proof $BL<d$. Neither logarithm in \eqref{dims}
is capped. Put
\[
 K=d/L>1,\qquad F_0=L\sqrt{KB},\qquad A=F_0+s .
\]
To see how many updates to allow, take $T>N$. Independent $\Lap(1)$
noise $\xi$ on the bins leaves a residual $-\xi$ of mean energy
$N\E\norm{\xi}_2^2=2N^2$. By \eqref{noexit} we would like
$k\theta^2\gtrsim N^2$. A noise scale of order $\sqrt k$ keeps
the curvature bounded and leads to a threshold of order
$\sqrt k\log(eT/k)$. At $k=N/L$ these choices agree, since
\[
 \log(eT/k)=L+\log L\asymp L,\qquad
 \sqrt k\log(eT/k)\asymp\sqrt{NL}.
\]

\subsection*{The layers}
In \eqref{chain} use
\begin{equation}\label{schedule}
 \pi_i=(d/N)^2\,2^{-4i},\qquad
 J=\min\{i\ge1:N\pi_i\le F_0\},\qquad
 \kappa_i=
 \begin{cases}
  2^{-i/4},&1\le i<J,\\
  1,&i=J .
 \end{cases}
\end{equation}
This stops as soon as the last perturbation has expected $\ell_1$
norm at most $F_0$ with Laplace rate one. For $0\le j<J$ set
\begin{equation}\label{params}
 k_j=\lfloor K2^{-j}\rfloor,\quad
 \sigma_j=C_0\sqrt{KB}\,2^{-j/4},\quad
 \theta_j=C_1 A(1+j/L)2^{-j/4}.
\end{equation}
Choose $C_0$ large enough for privacy, then $C_1$ large enough for
accuracy. The sum of the thresholds is at most
$C_1 A\sum_{j\ge0}(1+j)2^{-j/4}\lesssim A$.

When $N\ge T$, set $v=x$. Layer zero answers directly on $v_0=x+w_1$. Here
$k_0=T$ and $\sigma_0=C_0F_0$. Draw its noise vector with density
\[
 Z_{\rm dir}^{-1}g(u)e^{-\norm u_\infty},\qquad
 Z_{\rm dir}=\int_{\R^T} g(u)e^{-\norm u_\infty}\,du,
\]
where $g$ is the density in \eqref{direct} at scale $\sigma_0$.
When $N<T$, form $y=x+\xi$ and include $\ip{q_t}y$ in every
answer. Take $v=x-y$ in \eqref{chain}, so layer zero now corrects
$v_0=-\xi+w_1$. In both cases layers $1\le j<J$ correct
$v_j=-w_j+w_{j+1}$. Each correction uses the procedure of
Section~\ref{tools} with parameters \eqref{params}. If $a_{jt}$
is the answer of layer $j$ to row $q_t$, the public answer is
$\sum_{j<J}a_{jt}$, plus $\ip{q_t}y$ when $N<T$. In either case
$\sum_{j<J} v_j=v+w_J$, so
\[
 o_t-\ip{q_t}x=\ip{q_t}{w_J}
 +\sum_{j<J}\big(a_{jt}-\ip{q_t}{v_j}\big).
\]

Let $\mathcal C$ be the set of correction layers. For each
$j\in\mathcal C$ we have
\begin{equation}\label{stop}
 F_0\le \frac{d^2}{N}2^{-4j}\le d\,2^{-4j}.
\end{equation}
For $j\ge1$ this follows from $j<J$ in \eqref{schedule}. At
$j=0$ a correction occurs only for $N<T$, when $d=N$.
Consequently
\[
 2^{4j}\le d/F_0=\sqrt{K/B},\qquad
 K2^{-j}\ge K^{7/8}\ge1,\qquad
 \tfrac12 K2^{-j}\le k_j\le K2^{-j}\le T .
\]
Also $N/d\le d/F_0\le\sqrt K$ whenever $\mathcal C$ is nonempty,
so $B\le 1+\tfrac12\log K$ in that case.

\subsection*{Sampling the perturbations}
Under the proposal law, denoted by $\Pr_0$, draw all $w_i$
independently as in \eqref{chain}. For $N<T$ also draw $\xi$ from the product
$\Lap(1)$ law, independently of the $w_i$. Put
\begin{equation}\label{penalty}
 R_j=\frac{\sqrt{k_j}\theta_j}{4\sqrt N},\qquad
 D_j(u)=\frac{k_j}{\sigma_j^2}(\norm u_2-R_j)_+^2
 \quad(j\in\mathcal C).
\end{equation}
Accept the entire draw with probability
$\exp(-\sum_{j\in\mathcal C}D_j(v_j))$. On rejection resample
everything, including $\xi$ if present. Each $v_j$ in this sum
depends only on the drawn noises. In particular, the accepted law and the constant
\[
 d\Pr_{\rm acc}=\frac{\exp(-\sum_{j\in\mathcal C}D_j(v_j))}
                         {Z_{\rm acc}}\,d\Pr_0,\qquad
 Z_{\rm acc}=\E_0\exp\Big(-\sum_{j\in\mathcal C}D_j(v_j)\Big)
\]
are independent of $x$. The layers use independent internal randomness, independent also
of this sampling step.

\subsection*{Privacy of the joint transcript}
Fix the analyst's coins. Enlarge the transcript by recording every
correction bit, the vector $a=(a_{0t})_{t\le T}$ when $N\ge T$,
and $y$ when $N<T$. These data determine the public answers and
hence the rows $q_t$ on the path. Write $Q$ for their matrix.

Fix a feasible record. Feasibility depends only on the update and
stopping rules, since a test can have either outcome on every
input. For $j\in\mathcal C$ let $P_j(u)$ be the probability in
Lemma~\ref{bits} of the recorded bits with these rows and input $u$.
Given the perturbations, every test constraint now involves only
the internal randomness of its own layer. In the direct case fix all
bit strings. The map from $a$ to its noise $a-Qv_0$ is a translation
in each coordinate given the preceding coordinates, because $q_t$
is chosen before $a_t$. Its change of variables preserves Lebesgue
measure. Integrating the separate bit constraints against the
independent internal laws therefore gives a product of factors
on this path. Conditioning on the random matrix $Q$ would not
justify such a product.

The factors in \eqref{rec} on this path are
\[
 \begin{array}{lll}
 j\in\mathcal C & f_j(u)=P_j(u)e^{-D_j(u)}, & \psi_j(u)=0,\\[2pt]
 j=0,\ N\ge T & f_0(u)=g(a-Qu)/Z_{\rm dir},
                 & \psi_0(u)=\norm{a-Qu}_\infty .
 \end{array}
\]
With counting measure on the bits and Lebesgue measure on the
numerical coordinates, the joint density is
\[
 p_x=
 \frac{1}{Z_{\rm acc}}
 \begin{cases}
 G_0(x),&N\ge T,\\
 2^{-N}e^{-\norm{y-x}_1}G_0(x-y),&N<T.
 \end{cases}
\]
In the second line the Laplace factor comes from the proposal
$\xi=y-x$. The acceptance weight $e^{-D_0(x-y+w_1)}$ is inside
$G_0$. In particular the marginal law of $y$ after acceptance
need not be Laplace.

To bound the curvature of $f_j$ for a correction, let $P$ be the
Euclidean projection of $u$ onto the ball of radius $R_j$.
Differentiating \eqref{penalty} gives
$\nabla D_j(u)=2(k_j/\sigma_j^2)(u-P)$, including on the boundary.
Testing the same point $P$ at $u+h$ gives
\[
 D_j(u+h)\le \frac{k_j}{\sigma_j^2}\norm{u+h-P}_2^2
 =D_j(u)+\ip{\nabla D_j(u)}h+\frac{k_j}{\sigma_j^2}\norm h_2^2 .
\]
Thus Lemma~\ref{bits} gives squared curvature bound
$(10/3+2)k_j/\sigma_j^2$ in \eqref{taylor}. For the direct layer,
$\norm{Qe_i}_\infty\le1$ gives $r_0^2\le T/\sigma_0^2$ by
\eqref{direct} and $b_0\le1$ for $\psi_0$. In either case
\[
 r_j\le\frac{3\sqrt{k_j}}{\sigma_j}\le
 \frac{3\,2^{-j/4}}{C_0\sqrt B}\le\kappa_{j+1},
 \qquad \log(e/\pi_{j+1})=2B-1+4(j+1)\log2 .
\]
The common normalizer cancels. We have $\sum_j b_j\le1$ and
$\sum_{i=1}^J\kappa_i\le1+\sum_{i\ge1}2^{-i/4}$. Including the
possible Laplace factor, \eqref{cost} gives
\[
 \Lip_1(\log p_x)\le 1+\Lip_1(\log G_0)
 \lesssim 1+\sum_{j\ge0}2^{-j/4}(1+\sqrt{1+j/B})\lesssim1 .
\]
The Lipschitz constant here is in $x$ at the fixed transcript.
Integrating over the enlarged transcript proves \eqref{metric}.

\subsection*{Accuracy}
For the calculation at $j=0$ when $N<T$, write
$w_0=\xi$ and $\pi_0=\kappa_0=1$. For $j\in\mathcal C$ the
proposal coordinates are centered and independent, so
\begin{align*}
 N\E_0\norm{v_j}_2^2
 &=2N^2\big(\pi_j/\kappa_j^2+\pi_{j+1}/\kappa_{j+1}^2\big)
 \le4d^2\,2^{-7j/2},\\
 NR_j^2&=\frac{k_j\theta_j^2}{16}
 \ge\frac{C_1^2}{32}K F_0^2\,2^{-3j/2}
 =\frac{C_1^2}{32}d^2 B\,2^{-3j/2}.
\end{align*}
On the event that every $D_j$ is zero the draw is always accepted.
Hence
\[
 1-Z_{\rm acc}\le\sum_{j\in\mathcal C}
 \frac{\E_0\norm{v_j}_2^2}{R_j^2}
 \le\frac{128}{C_1^2B}\sum_{j\ge0}2^{-2j}\le\tfrac12 .
\]
The first condition of \eqref{noexit} fails only if
$\norm{v_j}_2>2R_j$. In this event, by \eqref{stop},
\begin{align*}
 D_j(v_j)&\ge\frac{k_j^2\theta_j^2}{16N\sigma_j^2}
 \ge\frac{C_1^2}{64 C_0^2}\frac{d^2}{N}2^{-2j}
          \left(\frac A{F_0}\right)^2\\
 &\ge\frac{C_1^2}{64 C_0^2}2^{2j}\frac{A^2}{F_0}
 \ge 4A .
\end{align*}
If any such failure occurs the entire draw has weight at most
$e^{-4A}$. Its probability under the accepted law is at most
$e^{-4A}/Z_{\rm acc}\le2e^{-4A}$.

For the comparison noises in layer $j$, set
\[
 u_j=\frac{\theta_j}{8\sigma_j}
 =\frac{C_1}{8C_0}(L+j)\frac A{F_0}.
\]
The threshold in \eqref{maxtail} is covered since
$\log(4eT/k_j)\le L+\log(8L)+j\log2\lesssim L+j$.
Also, using $B\le1+\tfrac12\log K$,
\[
 \frac{k_jL}{F_0\log^2(ek_j)}
 \ge\frac{K^{3/8}}{2\sqrt B\log^2(eK)}
 \ge\frac{K^{3/8}}{2\log^{5/2}(eK)}\ge c>0 .
\]
The last function is positive and continuous on $[1,\infty)$
and tends to infinity. Thus the failure probability for the second
condition of \eqref{noexit} in this layer is at most
\[
 \Pr\{|b|+\norm z_\infty>2u_j\}
 \le e^{-k_j u_j}+e^{-ck_j u_j/\log^2(ek_j)}
 \le2e^{-c'(C_1/C_0)(A+j)},
\]
where $A\ge F_0\ge L$. Summing the geometric series gives at most
$e^{-3A}$ for $C_1/C_0$ large enough.

The last perturbation and the direct noise have simple exponential
moments. Since $\kappa_J=1$ and $N\pi_J\le F_0$,
\[
 \E e^{\norm{w_J}_1/2}
 \le 2\E_0 e^{\norm{w_J}_1/2}
 =2(1-\pi_J+2\pi_J)^N\le2e^{F_0}.
\]
Let $X$ be the maximum absolute direct noise, zero if there is no
direct layer. When present it satisfies
\[
 \E e^X=Z_{\rm dir}^{-1}\int g(u)\,du=Z_{\rm dir}^{-1}
 \le \exp(\E_g\norm u_\infty)\le e^{C_*\sigma_0}
 =e^{C_* C_0 F_0}.
\]
For a sufficiently large absolute $C'$, each of these two noise
terms exceeds $C'A$ with probability at most $e^{-3A}$. The union
$\mathcal B$ of all exceptional events has probability at most
$2e^{-4A}+3e^{-3A}\le e^{-2A}$, since $A\ge2$. On its complement,
\[
 \err\le \norm{w_J}_1+X+\tfrac54\sum_{j\in\mathcal C}\theta_j
 \lesssim A .
\]

For the expectation we keep $s=1$ fixed. Jensen's inequality in the
last two moment estimates gives $\E(\norm{w_J}_1+X)\lesssim F_0$.
Even on $\mathcal B$ the error of layer $j\in\mathcal C$ is at most
$\sqrt N\norm{v_j}_2+k_j\theta_j$. By Cauchy--Schwarz its total
contribution, summed over these layers on $\mathcal B$, is at most
\[
 \Pr(\mathcal B)^{1/2}\sum_{j\in\mathcal C}
 \left(\sqrt{2N\E_0\norm{v_j}_2^2}+k_j\theta_j\right)
 \lesssim e^{-A}(d+KA)\lesssim d^2e^{-\sqrt d}=O(1).
\]
Here we summed $2^{-7j/4}$, used $\sum_j\theta_j\lesssim A$,
and applied $K\le d$, $\sqrt d\le F_0\le d$. The bound on $\mathcal B^c$ now gives $\E\err\lesssim F_0$.
\end{proof}

\section{From a tail estimate to bounded error}

To get pure $\alpha$-privacy from \eqref{metric}, run the mechanism
on $\alpha x/C$ and return $o_t=(C/\alpha)\widetilde o_t$ for each
internal answer $\widetilde o_t$. The analyst reading these rescaled
answers is a valid adaptive analyst for the internal mechanism. On
adjacent histograms the exponent in \eqref{metric} is $\alpha$, and
\[
 |o_t-\ip{q_t}x|=\frac C\alpha
 \left|\widetilde o_t-\ip{q_t}{\alpha x/C}\right|.
\]
We can take $\alpha=\rho$. Pure $\rho$-privacy implies \eqref{dp}, since
\begin{equation}\label{convert}
 P_x(E)-e^\eps P_{x'}(E)\le(1-e^{-\delta})P_x(E)\le\delta .
\end{equation}

A tail bound still allows the mechanism to give a very inaccurate
answer. By the time we detect such an answer we may have published
a long prefix. We keep the prefix and retry just the unanswered
part of the interaction.

\begin{lemma}\label{retry}
Fix a class of queries of sensitivity at most one. Suppose a pure
$(\rho/16)$-private mechanism answers up to $m$ adaptive queries
from this class, with probability at most
$p\le\delta/(100m\rho)$ of any error exceeding $R$, uniformly over
inputs and analysts. If $\delta>0$, there is an $(\eps,\delta)$-private
mechanism for the same $m$ rounds with every error at most
$R+1+1/\rho$ almost surely.
The assertion allows answers in a normed space, with error and
sensitivity measured in its norm.
\end{lemma}
\begin{proof}
For every proposed answer draw an independent threshold uniformly on
$[R+1,R+1+1/\rho]$. Release the proposal if its error is below the
threshold. On rejection discard the state and try again with a fresh
mechanism starting at this same query. Only accepted answers are
public. The analyst sees neither the thresholds nor the number of
attempts. From any public prefix a fresh run rejects at least one proposal
with probability at most $p$. Thus the probability of at least $k$
restarts is at most $p^k$, and the procedure terminates almost surely.

Fix the analyst's coins and a prefix. In analyzing one attempt we may
draw a full proposed path, letting the analyst see the proposals on
this hypothetical path. Applying the tests afterwards gives exactly
the same accepted prefix and first rejection as in the online procedure.
For this fixed path write $e_i(x)$ for the error of proposal $i$
at $x$. Couple the tests under $x,x'$ using the same thresholds.
Since $|e_i(x)-e_i(x')|\le1$, their conditional probability of
disagreeing at $i$ is bounded by
\[
 \min\{1,\rho |e_i(x)-e_i(x')|\}\one_{\{e_i(x)>R\}} .
\]
Indeed if $e_i(x)\le R$ both tests accept almost surely. Integrating
over the proposal law at $x$ and summing over at most $m$ tests gives
\[
 \Pr\{\text{any disagreement}\}\le m\rho p,\qquad
 \Pr\{\text{a rejection by the tests at }x'\}\le p .
\]
The second inequality holds because even one such rejection requires
$\max_i e_i(x)>R$.

Write $D$ for the supremum of the total variation distance of the
two fresh-run laws over adjacent inputs, public prefixes and
remaining horizons of at most $m$. For a fixed prefix let $P_x,P_{x'}$
denote these laws. Form a third law $H$ using the proposals at $x$
for the first attempt, but the tests and subsequent runs at $x'$.
Under the coupling, the probability of a discrepancy in the tests
is at most $m\rho p$. A common restart has probability at most $p$
and leaves both runs at the same prefix. Thus
\[
 \norm{P_x-H}_{\rm TV}\le m\rho p+pD .
\]
To compare $H$ with $P_{x'}$ we only change the first proposal law.
Everything thereafter is a common randomized map. Pure
$(\rho/16)$-privacy of that proposal gives
$\norm{H-P_{x'}}_{\rm TV}\le1-e^{-\rho/16}\le\rho/16$.
Taking the supremum and using $p\le1/100$ and $\delta\le\rho$,
\[
 D\le m\rho p+pD+\rho/16,\qquad
 D\le\frac{\delta/100+\rho/16}{1-1/100}
 \le\frac{29\rho}{396}<\rho/8 .
\]
Since $\rho/16\le\eps+\delta/16$, \eqref{convert} also gives
$H(E)\le e^\eps P_{x'}(E)+\delta/16$. Hence
\[
 P_x(E)-e^\eps P_{x'}(E)
 \le m\rho p+pD+\delta/16
 \le \delta\left(\frac1{100}+\frac1{800}+\frac1{16}\right)
 \le\delta .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}, upper bounds]
If $F<F_0$, then $T\le N$, $F=\sqrt{TW}$ and $W<T$.
Since $W\le\sqrt{TW}$,
Theorem~\ref{bounded} gives $\err\lesssim F/\rho$ almost surely. For $F=F_0$,
Proposition~\ref{pureprop} with $\alpha=\rho$ gives the expectation
bound at $s=1$ and, for $\beta>0$, the quantile bound
$O((F_0+\log(1/\beta))/\rho)$ at $s=\log(1/\beta)$.
We take $\beta_0\le e^{-1}$.

It remains to get an almost sure bound of order $(F_0+W)/\rho$
for $\delta>0$ and $F=F_0$. When $T>N$ and $F_0=N$, the horizon
may be arbitrarily long compared with $e^N$. Apply
Lemma~\ref{retry} just once to the vector query $x$ in $\ell_1$.
For the proposal $y=x+\xi$ with independent $\Lap(\rho/16)$ noises
take $R=32[N\log 2+\log(100\rho/\delta)]/\rho$. Then
\[
 \Pr\{\norm\xi_1>R\}\le e^{-\rho R/32}\E e^{\rho\norm\xi_1/32}
 =2^N e^{-\rho R/32}=\delta/(100\rho).
\]
The accepted histogram answers every row with error at most
$\norm{y-x}_1\le R+1+1/\rho$.

Otherwise $\log T\le 2F_0$. For $T\le N$ use
$\log T\le\sqrt T\le F_0$. For $T>N$ we have $L<N$ and
$\log T=\log N+L-1\le\sqrt N+L\le2\sqrt{NL}$.
Use Proposition~\ref{pureprop} with $\alpha=\rho/16$ and
\[
 s=\log(100T\rho/\delta)=\log 100+\log T+W-1\lesssim F_0+W .
\]
Any remaining horizon can be padded with zeros to length $T$.
Since $e^{-s}=\delta/(100T\rho)$, Lemma~\ref{retry} applies with
$m=T$ and $R=O((F_0+W)/\rho)$. Choosing the better of this bound
and the bound for $\beta>0$ proves \eqref{quant}.
\end{proof}

\section{Competing with the offline optimum}\label{ratios}

The offline optimum is lower semicontinuous, hence measurable.
Indeed, let $A_i\to A$. If $L_*=\liminf_i\OPT(A_i)$ is finite,
pass to a subsequence on which $\OPT(A_i)\to L_*$.
Choose private mechanisms within $1/i$ of the infima and denote
their output laws by $P_{i,x}$. For fixed $x$,
\[
 \int\norm y_\infty\,dP_{i,x}\le\norm{A_i x}_\infty+\OPT(A_i)+1/i .
\]
These laws are tight. Since the integer histograms are countable,
a diagonal subsequence converges weakly to $P_x$ for every $x$.
For adjacent $x,x'$ and continuous $0\le f\le1$, integrating the
privacy inequalities for $\{f>t\}$ over $0<t<1$ and passing to
the limit gives
$\int f\,dP_x\le e^\eps\int f\,dP_{x'}+\delta$.
Regularity extends this inequality to indicators. At each $x$ and
each $K>0$,
\begin{align*}
 \int(\norm{y-Ax}_\infty\wedge K)\,dP_x
 &=\lim_i\int(\norm{y-Ax}_\infty\wedge K)\,dP_{i,x}\\
 &\le\lim_i\big(\OPT(A_i)+1/i+\norm{(A_i-A)x}_\infty\big)=L_* .
\end{align*}
Letting $K$ increase to infinity gives $\OPT(A)\le L_*$, proving
lower semicontinuity.

\subsection{Stopping at a large normalized error}
Let $a_t=\norm{q_t}_\infty$. Send $q_t/a_t$ to a unit-cube
mechanism and multiply its answer by $a_t$, using a zero query
and returning zero when $a_t=0$. This is a causal transformation.
If $\err_1$ denotes the error of the internal mechanism,
Lemma~\ref{scalar} gives on every path
\[
 \err\le(\max_t a_t)\err_1,\qquad
 \OPT(Q)\gtrsim(\max_t a_t)/\rho,\qquad
 \err/\OPT(Q)\lesssim\rho\err_1 .
\]
Taking the expectation or the quantile in Theorem~\ref{main}
proves the first two upper bounds of Theorem~\ref{comp}.

For the converse fix a list $u_1,\ldots,u_M$ in the unit cube
with $M\le T$. Ask $\lambda_t u_t$, where
$\lambda_t=\Gamma^{t-M}$ and $\Gamma\ge4$. An analyst may stop after
any $\tau\le M$ and fill the remaining rounds with zeros.
The offline cost for the resulting matrix is at most
\begin{equation}\label{prefix}
 \OPT(Q)\le4\lambda_\tau/\rho\qquad(\tau\ge1).
\end{equation}
Indeed, row $t\le\tau$ has sensitivity at most $\lambda_t$.
Allocate pure privacy budget $\alpha_t=\rho\,2^{t-\tau-1}$
to it. Independent Laplace answers satisfy
\[
 \sum_{t\le\tau}\alpha_t=\rho(1-2^{-\tau})\le\rho,\qquad
 \E\err\le\sum_{t\le\tau}\frac{\lambda_t}{\alpha_t}
 =\frac{2\lambda_\tau}{\rho}
 \sum_{i=0}^{\tau-1}(2/\Gamma)^i\le\frac{4\lambda_\tau}{\rho}.
\]
The joint likelihood ratio is bounded by $e^{\sum_t\alpha_t}$,
so \eqref{convert} applies. The offline mechanism can use this
allocation because the list is fixed.

Suppose any offline mechanism for the unscaled list incurs maximum
error at least $R$ with probability $p$ or more at some input. Divide
the answers on the full scaled list by $\lambda_t$. This is a private
offline release, so it has such an input $x_*$. Now fix an analyst
that stops the first time
\[
 |o_t/\lambda_t-\ip{u_t}{x_*}|\ge R .
\]
The vector $x_*$ is a numerical constant in the analyst's rule, held
fixed when testing privacy at any two inputs. On input $x_*$ the
probability of stopping is at least $p$ by causality. At the
stopping time $\tau$, \eqref{prefix} gives
\[
 \err\ge\lambda_\tau R,\qquad
 \err/\OPT(Q)\ge \rho R/4 .
\]

With $\Gamma=4$, $R=cF/\rho$ and $p=c$ from Lemma~\ref{hard},
this gives an expected ratio at least $c^2F/4$ and a quantile at
least $cF/4$ for $\beta<c$.
A single coordinate query has offline optimum
$\asymp1/\rho$ by Lemma~\ref{scalar} and Laplace noise, so the same
lemma gives the remaining quantile term. More generally, if the
permitted nonzero norms lie in $[1/R_*,1]$, $R_*\ge1$, we can use
the subset construction for $h=\min\{T,1+\lfloor\log_4 R_*\rfloor\}$
rounds. Indeed the smallest scale is at least
$4^{1-h}\ge1/R_*$. This gives the same lower bound with $F$
evaluated at $(N,h)$.

\subsection{Comparing the two expectations}
With one bin one might release $x+Z$ once and use $q_t(x+Z)$
throughout. Take $\eps=1$, $\delta=0$ and $Z\sim\Lap(1)$. Then
$\err=|Z|\max_t|q_t|$, so the expected ratio is bounded by
Lemma~\ref{scalar}.

To see what happens if we average before dividing, fix $u>0$.
Ask $q_1=e^{-u}$ and take $q_2=1$ if
$|o_1|\ge u e^{-u}$, zero otherwise. At $x=0$ the second row is
nonzero exactly when $|Z|\ge u$. As the offline mechanism can also
release a single noisy count,
\[
 \E\err\ge u\Pr\{|Z|\ge u\}=u e^{-u},\qquad
 \E\OPT(Q)\le e^{-u}+\Pr\{|Z|\ge u\}=2e^{-u}.
\]
The ratio of expectations is at least $u/2$, however large $u$
is, for this two-round use of a single noisy count.

For $\delta>0$, row normalization and \eqref{quant} at $\beta=0$
give $\err\lesssim(F+W)\OPT(Q)$ almost surely. Taking expectations
gives the upper bound $O(F+W)$. To obtain $O(T)$ even under pure
privacy, we draw new noise whenever the scale has more than doubled.

Ignore zero rows. Begin a phase with scale $a$ equal to the norm of
its first row. A row of norm greater than $2a$ starts the next phase.
Within a phase use blocks of planned lengths $b=1,2,4,\ldots$.
At the start of each block draw an independent vector of $b$ noises
with density proportional to
\[
 \exp\{-b\rho\norm z_\infty/(8aT)\}.
\]
Add them in order until the block or phase ends. For a block with $\ell$ used coordinates the marginal density
is proportional to
\[
 \int_{\R^{b-\ell}}
 \exp\left\{-\frac{b\rho}{8aT}
 \max(\norm{z_{1:\ell}}_\infty,\norm w_\infty)\right\}\,dw ,
\]
with the original density when $\ell=b$. At fixed answers the
block boundaries and scales are determined. A neighbor changes
each used coordinate by at most $2a$, so the ratio of the two
integrands is at most $e^{b\rho/(4T)}$ pointwise. As in
Section~\ref{noise}, integration in reverse order justifies the
density for the used coordinates. In a phase lasting $h$ rows,
opening a block of length $2^j$ requires $h\ge2^j$. The sum of
the planned lengths is at most $2^{j+1}-1\le2h$ for the last
such block. Thus the full transcript has log likelihood ratio
at most $(\rho/(4T))\sum_{\rm blocks} b\le\rho/2$.

For the error calculation, condition on the history at the start
of the phase and draw even the blocks that may never be used. For the noise of block $b$ put
$U_b=\rho\norm z_\infty/(8aT)$. The radial integration in
Proposition~\ref{pureprop} gives $\E e^{bU_b/2}=2^b$. Hence
\[
 \Pr\{U_b>u\}\le 2^b e^{-bu/2}\le e^{-bu/4}\quad(u\ge4),
 \qquad
 \E\sup_{b=1,2,4,\ldots} U_b
 \le4+\sum_{j\ge0}\frac{4e^{-2^j}}{2^j}.
\]
The expected maximum error in this phase is at most
$CaT/\rho$. If $a^{(i)}$ are the successive starting
scales, each exceeds twice the preceding one. Summing the
conditional bounds over the phases gives
\[
 \E\err\lesssim \frac T\rho\,\E\sum_i a^{(i)}
 \le\frac{2T}{\rho}\E\max_t a_t\lesssim T\,\E\OPT(Q).
\]

\subsection{Accuracy on a prescribed history}
Stopping at the first large error leaves a problem for the ratio
of expectations. On paths with no large error the analyst reaches
the largest scale, and these paths alone could account for most
of $\E\OPT(Q)$. We will instead decide whether to ask a
particular row by looking at the history just before it.

Suppose $\E\err\le C\,\E\OPT(Q)$ for all inputs and analysts
using rows in the unit cube. Fixed nonzero lists give $C\ge1$.
Use the scaled list of length $M$ above with $\Gamma=H^T$ for
a constant $H\ge4$. For $Z_t=|o_t/\lambda_t-\ip{u_t}x|$ and
any event $E$ determined before round $t$ we claim that
\begin{equation}\label{conditional}
 \E_x[Z_t\one_E]\le B_0(\Pr_x(E)+\Gamma^{-1}),\qquad B_0=4C/\rho .
\end{equation}
Ask through row $t-1$, ask row $t$ only on $E$, and pad with
zeros. Causality and \eqref{prefix} give
\[
 \lambda_t\E_x[Z_t\one_E]
 \le\E_x\err\le C\,\E_x\OPT(Q)
 \le \frac{4C\lambda_t}\rho
       \big(\Pr_x(E)+\Gamma^{-1}\Pr_x(E^c)\big).
\]
Here the left side is computed on the full list. The middle terms
refer to the analyst who asks at most $t$ rows. If $t=1$ the
benchmark on $E^c$ is zero. Each $E$ specifies its own analyst.
In particular, a test input used in defining $E$ is held fixed
under changes of the private input.

Repeat a row $u$ for $r$ consecutive rounds with distinct scales,
where $r\le T$ is odd. Put $D_i=\{Z_i>HB_0\}$. For prescribed
indices $i_1<\cdots<i_h$ let $p_j$ be the probability of
$D_{i_1}\cap\cdots\cap D_{i_j}$, with $p_0=1$.
Apply \eqref{conditional} at $i_j$ to the preceding intersection.
Markov's inequality gives
\[
 p_j\le H^{-1}(p_{j-1}+\Gamma^{-1}),\qquad
 p_h\le H^{-h}+\frac{1-H^{-h}}{(H-1)\Gamma}\le2H^{-h},
\]
since $\Gamma=H^T$. The median $\widehat y$ of the rescaled
answers can fail only if at least $h=(r+1)/2$ of them fail.
Without assuming independence we obtain
\begin{equation}\label{median}
 \Pr_x\{|\widehat y-\ip ux|>HB_0\}
 \le2\binom rh H^{-h}\le2(2/\sqrt H)^r .
\end{equation}

Take $m,r,A,c$ from Lemma~\ref{hard} and use $M=mr$ slots,
with $u_{(i-1)r+j}$ equal to row $i$ of $A$ for $1\le j\le r$.
Choose $H$ so that $2(2/\sqrt H)^r<c4^{-r}$ for all $r\ge1$.
The medians form a private release of $Ax$. If $HB_0<cF/\rho$,
\eqref{median} would give, at every input,
\[
 \E_x\#\{i:|\widehat y_i-(Ax)_i|\ge cF/\rho\}
 \le 2m(2/\sqrt H)^r<cm4^{-r}.
\]
But \eqref{many} gives expectation at least $cm4^{-r}$ at some
input. Hence $4HC\ge cF$.

For the scalar bound, let $M=r$ be the largest odd integer at
most $T$ and repeat the first coordinate. Since $c\le1$, the same
choice of $H$ gives $2(2/\sqrt H)^r<c4^{-r}\le e^{-r}$. For $e^{-r}\le\beta_0$, Lemma~\ref{scalar} yields
\[
 \frac{4HC}{\rho}=HB_0\gtrsim\frac{\min(r,W)}\rho
 \gtrsim\frac{\min(T,W)}\rho .
\]
For bounded $T$ use $C\ge1$. Since
$\min(T,F+W)\le F+\min(T,W)\lesssim C$, this proves the last
lower bound in Theorem~\ref{comp}.

\subsection*{Larger fixed privacy parameters}
The estimates extend to $0\le\eps\le E$, $0\le\delta\le\delta_0<1$
and $\rho>0$, with constants and $\beta_0$ depending on $E,\delta_0$.
For upper bounds cap $\eps,\delta$ at $1,1/2$, respectively.
Denote capped quantities by primes and put $K_*=\max(1,E,2\delta_0)$.
Then $\rho/K_*\le\rho'\le\rho$ and $\delta/K_*\le\delta'\le\delta$.
For $\delta>0$ these inequalities give
$|W'-W|\le\log K_*$. For $\delta=0$ both are infinite. Thus
the rates change by at most constant factors.

In the two-point test with $g_0=1$ the error probability is at least
$(1-\delta_0)/(1+e^E)$. For $g_0>1$ the original estimate applies.
Reduce $\eta$ in Lemma~\ref{hard} to at most half the former bound.
Replace $32$ in $\ell$ by an integer $M_*\ge32(E+1)$ and set
$a=\eta b/(8M_*)$. Then $\ell>1$ gives
$16\rho\le\ell\le W$ and $\ell s\le1+M_*ad\le\eta bd/4$ for the
same large-$d$ regime. In Lemma~\ref{scalar} take
$v\ge\max(48,32(E+1))$ for the large-$v$ argument.
The prefix budgets and \eqref{convert} work unchanged.

For the competitive upper bounds only the mechanism uses the
capped parameters. The denominator is still the original offline
optimum. Indeed, the two-point test with the original parameters gives
\[
 \frac{\max_t\norm{q_t}_\infty}{\rho'}
 \le K_*\frac{\max_t\norm{q_t}_\infty}{\rho}
 \lesssim_{E,\delta_0}\OPT(Q)
\]
on each path. This is the comparison used in all three upper bounds.

\end{document}